\documentclass[11pt,a4paper]{article}
\usepackage[margin=29mm,top=26mm,bottom=27mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[sc]{mathpazo}
\usepackage{amsmath,amssymb,amsthm,microtype,fancyhdr,xcolor,enumitem}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true]{hyperref}
\definecolor{coal}{HTML}{242424}
\definecolor{slate}{HTML}{494949}
\hypersetup{pdftitle={The leading constant for three rational projections},
pdfauthor={Mack Grenfell},
pdfsubject={The asymptotic of the sum-difference exponent for three slopes},
linkcolor=coal,citecolor=coal,urlcolor=coal}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}{-3ex plus -1ex minus -.2ex}
{1.35ex plus .2ex}{\normalfont\large\bfseries\color{coal}}}
\makeatother
\newtheoremstyle{paper}{7pt}{7pt}{\itshape}{}{\color{coal}\bfseries}{.}{.5em}{}
\newtheoremstyle{plainer}{7pt}{7pt}{}{}{\color{coal}\bfseries}{.}{.5em}{}
\theoremstyle{paper}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\theoremstyle{plainer}
\newtheorem{rem}[thm]{Remark}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\bU}{\mathbf U}
\newcommand{\bX}{\mathbf X}
\newcommand{\bR}{\mathbf R}
\newcommand{\bC}{\mathbf C}
\newcommand{\Ex}{\mathbf E}
\newcommand{\Ent}{\mathbb H}
\newcommand{\eps}{\varepsilon}
\newcommand{\SD}{\operatorname{SD}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.2em,itemsep=2pt,topsep=4pt}
\begin{document}
\thispagestyle{first}
\begingroup\setlength{\parindent}{0pt}
{\fontsize{23}{27}\selectfont\bfseries The leading constant for\\three rational projections\par}
\vspace{8pt}
{\large Mack Grenfell\hfill{\normalsize 28 December 2026}\par}
\endgroup\vspace{11pt}
\noindent
\begingroup\small\textbf{Abstract.}
Let $a,b$ be coprime integers with $b>0$ and $a\notin\{0,b\}$, and let $\sigma(a,b)$ be the least exponent such that $bx+ay$ takes at most $N^{\sigma(a,b)}$ values on every finite set of rational pairs on which each of $x$, $y$ and $x+y$ takes at most $N$ values. Put $H=\max\{|a|,b,|a-b|\}$. We prove that
\[
 (2-\sigma(a,b))\log H\longrightarrow\tfrac12\log\tfrac43\qquad(H\to\infty),
\]
uniformly in $a,b$ and with no restriction on the size of the sets. Tao proved that $2-\sigma(a,b)$ has order $1/\log H$ and asked for the leading constant. Shin corrected the constant that Tao had proposed, evaluated it, and proved a lower bound for $\sigma(a,b)$ that gives one half of the limit. We prove the other half, using only Shannon's inequalities and elementary combinatorics. Shin's conjecture on the exact value of $\sigma(a,b)$ remains open for every $a,b$. The limit has been checked in Lean, together with an error term whose proof is given only there.\par\endgroup

\section{Introduction}\label{intro}

Let $a,b$ be coprime integers with $b>0$ and $a\notin\{0,b\}$. For a finite nonempty set $E\subset\Q^2$ put
\[
 N(E)=\max\{|x(E)|,|y(E)|,|(x+y)(E)|\},\qquad F(E)=|(bx+ay)(E)|,
\]
where $x,y$ are the coordinate functions. Two of the three inputs already determine the pair, so $F(E)\le N(E)^2$. Let $\sigma(a,b)$ be the least exponent with $F(E)\le N(E)^{\sigma(a,b)}$ for all $E$. Then $1\le\sigma(a,b)\le2$. Throughout,
\[
 H=\max\{|a|,b,|a-b|\}\ge2,\qquad c=\tfrac12\log\tfrac43=0.1438\ldots,
\]
and logarithms are natural.

\begin{thm}\label{main}
For every $\eps>0$ there is $H_0$ such that
\[
 \bigl|(2-\sigma(a,b))\log H-c\bigr|<\eps
\]
for all coprime integers $a,b$ with $b>0$, $a\notin\{0,b\}$ and $H\ge H_0$.
\end{thm}

If $b\to\infty$ and $a/b\to\alpha\in\R$, then $\log H=\log b+O_\alpha(1)$, and hence $(2-\sigma(a,b))\log b\to c$ for every $\alpha$. When $a/b$ is unbounded, $\log H$ cannot be replaced by $\log b$.

In the notation of Tao \cite{Tao}, $\sigma(a,b)=\SD(\{0,1,\infty\};a/b)$, where a slope $r$ stands for the projection $x+ry$ and $\infty$ for $y$. The exponent is the same if cardinalities are replaced by Shannon entropies of dependent rational random variables \cite[(1.1), (1.2)]{Tao}, \cite[\S7]{Li}. It is also invariant under projective maps of the slopes. So Theorem~\ref{main} applies to any three distinct rational input slopes, with the height of the output slope after the inputs have been moved to $0,1,\infty$. The order of the inputs does not matter, because $s\mapsto1-s$ and $s\mapsto1/s$ only permute $|a|,b,|a-b|$.

\paragraph{Earlier work.}
Exponents of this kind were introduced by Bourgain \cite{Bourgain} and developed by Katz and Tao \cite{KT} for the Kakeya problem. Tao \cite[Theorem 1.3(i)]{Tao} proved that $2-\sigma(a,b)$ has order $1/\log H$. In the regime $a/b\to\alpha$ he proved a lower bound for $\sigma(a,b)$ with a constant $c_\alpha$ defined by a variational problem \cite[Theorem 1.4]{Tao}, and tentatively conjectured that it is asymptotically an equality \cite[p.~5]{Tao}. The formula for $c_\alpha$ needed a correction, which was discussed on MathOverflow \cite{MO} and carried out by Shin \cite[Appendix A]{Shin}. Shin also showed that the corrected constant is $c$ for every $\alpha$, with the help of an entropy inequality of Carlen and Cordero-Erausquin \cite{CCE}, and proved \cite[Theorem 1.1]{Shin} that
\begin{equation}\label{shin}
 \sigma(a,b)\ \ge\ 2-\frac{\log(4/3)}{\log(a^2-ab+b^2)+\log(4/3)}
\end{equation}
for all $a,b$. Zong \cite{Zong} obtained the same bound independently at $a/b=-1$. By completing the square, $a^2-ab+b^2\ge\frac34H^2$. Thus \eqref{shin} gives $(2-\sigma(a,b))\log H\le c$ for every target, and this half of Theorem~\ref{main} is due to Shin. The new part is the opposite inequality,
\begin{equation}\label{new}
 F(E)\le N(E)^{2-(c-\eps)/\log H}\qquad\text{for all finite }E\subset\Q^2,\text{ if }H\ge H_0(\eps).
\end{equation}
Li \cite[p.~2]{Li}, writing on 23 December 2026, knew of no proof of the limit, and we have not found one in the literature.

Shin conjectures that equality holds in \eqref{shin} for all $a,b$ \cite[Conjecture 4.3]{Shin}. Theorem~\ref{main} agrees with this to first order and does not prove it for any $a,b$. In particular the classical exponent $\sigma(-1,1)$ is still unknown.

For $k$ further rational input slopes Tao conjectured that $2-\SD$ has order $1/D$, with constants depending on $k$, where $D$ is a measure of the complexity of the output. This is treated by Vaseghi \cite{Vaseghi}, Astra \cite{Astra} and Li \cite{Li}. Two ideas in our proof are taken from Astra \cite[\S\S3, 5]{Astra}. One is to use side information as a free parameter in a minimisation. The other is to hide repeated uses of one random variable behind separate blocks of independent noise. The conditional independence of the row sums and the column sums of an array near a minimum is modelled on work of Gowers, Green, Manners and Tao \cite[Proposition~5.1]{GGMT}.

\paragraph{The proof.}
Suppose that \eqref{new} fails for a sequence of targets. In Section~\ref{localize} we turn the failing sets into symmetric triples $X+Y+Z=0$ of random variables whose sums grow slowly, and whose mutual information $I(X;Y)$ is too small. In Section~\ref{split} we replace a triple by the sum of $n$ independent copies, or by the remaining copies given that sum. An appropriate minimum is preserved by both operations. At this minimum the entropy of a sum of $n$ copies grows like $\kappa\log n$, and the row sums and the column sums of a square array are almost independent given the total. Section~\ref{constant} deduces that the normalised information $\delta$ satisfies $\delta\ge\kappa\log(4/3)$, by observing $X=-(Y+Z)$ through two noisy channels. Section~\ref{coeff} shows that the output $bX+aY$ can only be large enough if $\kappa\ge\frac12$. Hence $\delta\ge c$, which is a contradiction. Section~\ref{finish} completes the proof and gives a short construction for the other direction, so that the proof of Theorem~\ref{main} does not depend on \cite{Shin}. Section~\ref{lean} describes what has been checked in Lean, including an error term.

\section{Symmetric triples and their gains}\label{gains}

All random variables take finitely many values. Those that we add take values in finite-dimensional vector spaces over $\Q$. We write $\Ent$ for Shannon entropy.

A \emph{labelled} variable is a random variable $X$ together with a second one, its label $S$, which is always known to the observer. An independent copy of $X$ comes with its own independent copy of $S$. We write $h$ and $I$ for entropy and mutual information \emph{conditional on all labels} of the variables involved. So $h(X)=\Ent(X\mid S)$ and $h(X+X')=\Ent(X+X'\mid S,S')$. We use two simple facts repeatedly.

\emph{Noise.} If $X,W,W'$ are independent labelled variables, then
\begin{equation}\label{noise}
 0\le h(X+W+W')-h(W+W')\le h(X+W)-h(W).
\end{equation}
Indeed the two differences are $I(X;X+W+W')$ and $I(X;X+W)$, and $X+W+W'$ arises from $X+W$ by adding independent noise.

\emph{Recovery.} If the observations $O_1,\dots,O_k$ together determine $T$, and $T$ is a function of $R$, then
\begin{equation}\label{recovery}
 \sum_i h(O_i)\ \ge\ h(O_1,\dots,O_k)=h(T)+h(O_1,\dots,O_k\mid T)\ \ge\ h(T)+h(O_1,\dots,O_k\mid R).
\end{equation}

A \emph{symmetric triple} is a labelled variable $P=(X,Y,Z)$ with $X+Y+Z=0$ and the following property: whenever the three entries are permuted, or all three are negated, there is a permutation of the values of the label $S$ after which the joint law of the triple and the label is the same as before. For fixed $S$ no symmetry is required. Since distinct copies are independent, we may permute or negate the entries of one copy among several without changing any entropy conditional on the labels. Put
\[
 M=h(X)=h(Y)=h(Z),\qquad D=I(X;Y)=2M-h(P)\ge0 .
\]

Let $(X_i,Y_i,Z_i)$ be independent copies of $P$. For integers $s,t\ge0$ with $s+t\ge1$ we define the \emph{gain}
\[
 \gamma(s,t)=h\bigl(Y_1+\dots+Y_{s+t}\,\big|\,X_{s+1},\dots,X_{s+t}\bigr)-M .
\]
Thus $s$ of the summands are ordinary copies of $Y$. The other $t$ are \emph{tagged}: their partner $X_i$ is revealed. Write $\gamma(s)=\gamma(s,0)$. We have $\gamma(1)=0$ and $\gamma(0,1)=h(Y\mid X)-M=-D$.

\begin{lem}\label{basic}
The gain $\gamma(s,t)$ is nondecreasing in $s$ and in $t$, and its increments $\gamma(s+1,t)-\gamma(s,t)$ and $\gamma(s,t+1)-\gamma(s,t)$ are nonincreasing in $s$ and in $t$. Moreover
\[
 \gamma(s,t)\le\gamma(s+t)\le(s+t-1)\gamma(2),\qquad \gamma(s,t)\ge0\ \ (s\ge1),\qquad \gamma(0,t)\ge-D .
\]
\end{lem}
\begin{proof}
A tagged copy is a labelled variable with label $(S_i,X_i)$, so the first sentence is \eqref{noise}. Forgetting the tags gives $\gamma(s,t)\le\gamma(s+t)$. The increments of $\gamma(\cdot)$ are at most $\gamma(2)-\gamma(1)=\gamma(2)$. The lower bounds follow from monotonicity and the values at $(1,0)$ and $(0,1)$.
\end{proof}

Define
\[
 e(0,0)=D,\qquad e(s,t)=\gamma(s,t)+\tfrac{t+1}2D\quad(s+t\ge1).
\]
By Lemma~\ref{basic} these numbers are nonnegative, and since $e(2,0)=\gamma(2)+D/2$,
\begin{equation}\label{ebound}
 0\le e(s,t)\le(s+t+1)\bigl(e(0,0)+e(2,0)\bigr).
\end{equation}

\section{Splitting a sample}\label{split}

Let $P$ be a symmetric triple and $n\ge2$. Take independent copies $P_1,\dots,P_n$ with labels $S_1,\dots,S_n$ and form two new triples.
\begin{itemize}[leftmargin=1.6em,itemsep=2pt,topsep=4pt]
\item $P^+=P_1+\dots+P_n$, with label $(S_1,\dots,S_n)$.
\item $P^-=(P_2,\dots,P_n)$, a triple of vectors $(X_i)_{i\ge2},(Y_i)_{i\ge2},(Z_i)_{i\ge2}$, with label $(S_1,\dots,S_n,P^+)$.
\end{itemize}
Both are symmetric, because permuting or negating the entries of all the $P_i$ acts in the same way on $P^+$. Quantities belonging to $P^\pm$ carry a superscript $\pm$.

\begin{lem}\label{splitting}
There are numbers $L\ge0$, $J(s,t)\ge0$ and $0\le\lambda(s,t)\le tL$ such that, for $s+t\ge1$,
\begin{align}
 M^+&=M+\gamma(n),\qquad M^++M^-=nM-L,\qquad D^++D^-=nD-2L,\label{MD}\\
 \gamma^+(s,t)&=\gamma(ns,nt)-\gamma(n)+\lambda(s,t),\label{plus}\\
 e^+(s,t)+e^-(s,t)&\le n\,e(s,t)-J(s,t).\label{esplit}
\end{align}
Moreover, let $(X_{ij},Y_{ij},Z_{ij})$, $1\le i,j\le n$, be independent copies of $P$, let $\bR$ and $\bC$ be the lists of the row sums and of the column sums of $(Y_{ij})$, and let $W$ be their common total. Then
\begin{equation}\label{square}
 I\bigl(\bR;\bC\,\big|\,W,(X_{ij})_{i,j}\bigr)\le J(0,n).
\end{equation}
\end{lem}
\begin{proof}
Let $(X_{ij},Y_{ij},Z_{ij})$ be independent copies of $P$ for $1\le i\le n$ and $1\le j\le s+t$. Column $j$ is used for the $j$th copy of $P^\pm$. Let
\[
 x_j=\sum_iX_{ij},\qquad y_j=\sum_iY_{ij},\qquad R_i=\sum_jY_{ij},\qquad W=\sum_iR_i=\sum_jy_j,
\]
let $\bR=(R_i)_i$ and $\bU=(x_j,y_j)_j$, and let $\bX$ be the list of the $X_{ij}$ with $j>s$. The triple $P^+$ is determined by its first two entries. So by definition
\[
 M^++\gamma^+(s,t)=h\bigl(W\mid (x_j)_{j>s}\bigr),\qquad
 M^-+\gamma^-(s,t)=h\bigl((R_i)_{i\ge2}\mid\bX,\bU\bigr)=h(\bR\mid\bX,\bU).
\]
In the second formula the definition reveals only the $X_{ij}$ with $i\ge2$, $j>s$, but together with $\bU$ these determine all of $\bX$. Also $\bU$ determines $W$, and hence $R_1$ once the other $R_i$ are known. The rows are independent, so $h(\bR\mid\bX)=n(M+\gamma(s,t))$. Put
\[
 \lambda(s,t)=h\bigl(W\mid (x_j)_{j>s}\bigr)-h(W\mid\bX),\qquad
 J(s,t)=I(\bR;\bU\mid W,\bX).
\]
Both are nonnegative. Since $h(\bR\mid\bX,\bU)=h(\bR\mid\bX)-h(W\mid\bX)-J(s,t)$, adding the two formulas gives
\begin{equation}\label{sum}
 M^++M^-+\gamma^+(s,t)+\gamma^-(s,t)=n\bigl(M+\gamma(s,t)\bigr)+\lambda(s,t)-J(s,t).
\end{equation}
For $(s,t)=(1,0)$ the gains and $\lambda$ vanish, and this is the second formula in \eqref{MD} with $L=J(1,0)$. The first formula in \eqref{MD} is the definition of $\gamma(n)$. By the chain rule $h(P^+)+h(P^-)=h(P_1,\dots,P_n)=nh(P)$, which gives the third.

Given $\bX$, the total $W$ is a sum of $ns$ ordinary and $nt$ tagged copies of $Y$. Hence $M^++\gamma^+(s,t)=M+\gamma(ns,nt)+\lambda(s,t)$, which is \eqref{plus}.

To bound $\lambda(s,t)=I(W;\bX\mid (x_j)_{j>s})$, note that $W$ is a function of $(y_j)_{j\le s}$ and $(y_j)_{j>s}$, and that the columns are independent. Therefore
\[
 \lambda(s,t)\le\sum_{j>s}I\bigl(y_j;(X_{ij})_i\mid x_j\bigr)=t\,I\bigl((X_i)_{i\le n};{\textstyle\sum_i}Y_i\,\big|\,{\textstyle\sum_i}X_i\bigr)=tL.
\]
In the last step we exchanged the roles of $X$ and $Y$ in $L=J(1,0)=I\bigl((Y_i)_i;\sum_iX_i\mid\sum_iY_i\bigr)$. For $s+t\ge1$, \eqref{sum} and \eqref{MD} now give
\[
 e^+(s,t)+e^-(s,t)=n\,e(s,t)+L+\lambda(s,t)-J(s,t)-(t+1)L\le n\,e(s,t)-J(s,t).
\]
Finally, for $(s,t)=(0,n)$ the list $\bX$ consists of all $X_{ij}$, and the column sums $y_j$ are part of $\bU$. This proves \eqref{square}.
\end{proof}

\begin{lem}\label{target}
Let $T=bX+aY$ with $a,b\in\Z$, and let $T^\pm$ be the corresponding variables for $P^\pm$. Then
\begin{align*}
 h(T^+)-M^+&\ge h(T)-M-\gamma(n),\\
 h(T^-)-M^-&\ge(n-1)(h(T)-M)-2\gamma(n)-D .
\end{align*}
\end{lem}
\begin{proof}
Let $T_i=bX_i+aY_i$. We have $T^+=\sum_iT_i$, so $h(T^+)\ge h(T)$ by \eqref{noise}, and $M^+=M+\gamma(n)$. Next, $T^-=(T_2,\dots,T_n)$ is a function of $(P_2,\dots,P_n)$, and hence
\[
 h(T^-)\ge(n-1)h(T)-I\bigl(P_2,\dots,P_n;P^+\bigr).
\]
The last term equals $h(P^+)-h(P)\le2M^+-(2M-D)=2\gamma(n)+D$. Finally $M^-=(n-1)M-\gamma(n)-L\le(n-1)M$.
\end{proof}

A \emph{trial} is a symmetric triple $P$ together with a real number $d>0$ and integers $a,b$ and $H\ge2$ with $|a|,|b|\le H$. We call a sequence of trials \emph{admissible} if
\begin{equation}\label{admissible}
 H\to\infty\qquad\text{and}\qquad \liminf\ \frac{h(bX+aY)-M}{d\log H}\ge1 .
\end{equation}
All limits are along the sequence, and $o(d)$ refers to it. The spaces, labels, scales $d$ and coefficients may change from term to term.

\begin{prop}\label{extremal}
Suppose that there is an admissible sequence with $\gamma(2)/d$ bounded and $\limsup D/d<c$. Then there is an admissible sequence such that $D/d\to\delta$ for some $\delta<c$, the limits
\[
 F(s,t)=\lim\gamma(s,t)/d
\]
exist for all $s+t\ge1$, and the following holds with some $\kappa\ge0$ for all $n\ge1$.
\begin{enumerate}
\item $F(n,0)=\kappa\log n$ and $F(0,n)=\kappa\log n-\delta$.
\item $F(ns,nt)=F(s,t)+\kappa\log n$ for all $s+t\ge1$.
\item In the notation of \eqref{square}, $I(\bR;\bC\mid W,(X_{ij})_{i,j})=o(d)$.
\end{enumerate}
\end{prop}
\begin{proof}
The \emph{profile} of a trial is the point $p=(e(s,t)/d)_{s,t\ge0}$ of $[0,\infty)^{\Z_{\ge0}^2}$. Let $\mathcal L$ be the set of all coordinatewise limits of profiles along admissible sequences. It is closed under coordinatewise convergence: if $p^{(j)}\to p$ with $p^{(j)}\in\mathcal L$, choose for each $j$ one trial from a sequence with limit $p^{(j)}$, so far out that $H\ge j$, the quotient in \eqref{admissible} is at least $1-1/j$, and the first $j$ coordinates (in a fixed enumeration of $\Z_{\ge0}^2$) differ from those of $p^{(j)}$ by at most $1/j$. These trials form an admissible sequence with limit $p$.

By \eqref{ebound}, all coordinates are bounded along the given sequence. After passing to a subsequence we obtain $p_0\in\mathcal L$ with $p_0(0,0)<c$. Fix $\theta>0$ such that the functional $\Phi(p)=p(0,0)+\theta p(2,0)$ satisfies $\Phi(p_0)<c$. By \eqref{ebound} the set $\{p\in\mathcal L:\Phi(p)\le\Phi(p_0)\}$ is bounded in every coordinate. Hence it is compact, and $\Phi$ attains its minimum on $\mathcal L$. The set of minimisers is compact as well. Minimising the coordinates one after the other in the fixed enumeration, we obtain the minimiser $p\in\mathcal L$ that is smallest in the lexicographic order. We have $p(0,0)\le\Phi(p)<c$.

Take an admissible sequence with profiles converging to $p$, and let $n\ge2$. Split every triple into $P^+$, with scale $d$, and $P^-$, with scale $(n-1)d$. Keep $a,b,H$. The numbers $\gamma(n)/d$ and $D/d$ are bounded, so by Lemma~\ref{target} both new sequences are admissible. By \eqref{MD} and \eqref{esplit} their profiles $p^\pm$ satisfy
\begin{equation}\label{average}
 p^+(s,t)+(n-1)p^-(s,t)\le n\frac{e(s,t)}d-\frac{J(s,t)}d ,
\end{equation}
where we put $J(0,0)=2L$. In particular they are bounded. Consider a subsequence along which $p^\pm\to q^\pm\in\mathcal L$. Then $q^++(n-1)q^-\le np$ in every coordinate, and therefore $\Phi(q^+)+(n-1)\Phi(q^-)\le n\Phi(p)$. So $q^+$ and $q^-$ are minimisers of $\Phi$. Suppose that one of them is not $p$, and consider the first coordinate in which $q^+$ or $q^-$ differs from $p$. By the choice of $p$, both are at least $p$ in this coordinate, and one is larger. This contradicts $q^++(n-1)q^-\le np$. Hence $q^+=q^-=p$. This holds for every convergent subsequence, so $p^+\to p$ and $p^-\to p$ along the whole sequence. By \eqref{average}, $J(s,t)=o(d)$ for all $s,t$, and $L=o(d)$.

Put $\delta=p(0,0)$ and $F(s,t)=p(s,t)-\frac{t+1}2\delta$. Then $D/d\to\delta$, $\gamma(s,t)/d\to F(s,t)$, and also $\gamma^+(s,t)/d\to F(s,t)$. Since $\lambda(s,t)\le tL=o(d)$, \eqref{plus} gives
\begin{equation}\label{scaling}
 F(s,t)=F(ns,nt)-F(n,0)\qquad(n\ge2,\ s+t\ge1),
\end{equation}
which is trivial for $n=1$. For $t=0$ this reads $F(ns,0)=F(n,0)+F(s,0)$. As $F(\cdot,0)$ is nonnegative and nondecreasing, it follows that $F(n,0)=\kappa\log n$ with $\kappa\ge0$, by the usual comparison of powers of $n$ with powers of $2$. Now \eqref{scaling} is (ii). From $\gamma(0,1)=-D$ we get $F(0,1)=-\delta$, and (ii) with $(s,t)=(0,1)$ gives the second half of (i). Finally (iii) follows from \eqref{square} for $n\ge2$ and is trivial for $n=1$.
\end{proof}

\section{The constant}\label{constant}

In this section we fix an admissible sequence with the properties in Proposition~\ref{extremal}. We first bound the information that two tagged sums share if they have one summand in common.

\begin{lem}\label{shared}
Let $n\ge2$, and let $A$ and $B$ be sums of $n$ tagged copies of $Y$ which have one summand in common and are otherwise independent. Conditional on all tags,
\[
 I(A;B)\le\frac{\kappa d}n\log\frac n{n-1}+o(d).
\]
\end{lem}
\begin{proof}
Consider an $n\times n$ array of tagged copies of $Y$ with row sums $\bR=(R_1,\dots,R_n)$, column sums $\bC=(C_1,\dots,C_n)$ and total $W$. All information here is conditional on the tags. The columns are independent, so
\[
 \sum_{j=1}^nI(R_1;C_j)\le I(R_1;\bC)=I(R_1;W)+I(R_1;\bC\mid W)=I(R_1;W)+o(d)
\]
by Proposition~\ref{extremal}(iii). Given $R_1$, the total is a sum of $n(n-1)$ further tagged copies. Hence, by Proposition~\ref{extremal}(i),
\[
 I(R_1;W)=\gamma(0,n^2)-\gamma(0,n(n-1))=\kappa d\log\frac n{n-1}+o(d).
\]
All terms on the left are equal by symmetry, and $(R_1,C_1)$ has the same law as $(A,B)$.
\end{proof}

\begin{lem}\label{difference}
For all $s\ge0$ and $t\ge1$,
\[
 F(2s+1,2t)-F(2s,2t)\le2\bigl(F(s+1,t)-F(s,t+1)\bigr)+\frac\kappa{t+1}\log\frac{t+1}t .
\]
\end{lem}
\begin{proof}
Let $V$ be a sum of $s$ ordinary and $t$ tagged copies of $Y$, let $V'$ be an independent copy of $V$, and let $(X,Y,Z)$ be a further independent copy of $P$. We observe $X$ through
\[
 A=V+Y,\qquad B=V'+Z .
\]
Since $A+B=V+V'-X$, and $-X$ may be replaced by an ordinary copy of $Y$,
\[
 I(X;A,B)\ge I(X;V+V'-X)=\gamma(2s+1,2t)-\gamma(2s,2t).
\]
On the other hand,
\[
 I(X;A,B)\le I(X;A)+I(X;B)+I(A;B\mid X).
\]
Here $I(X;A)=h(V+Y)-h(V+Y\mid X)=\gamma(s+1,t)-\gamma(s,t+1)$. By the symmetry between $Y$ and $Z$, $I(X;B)$ has the same value. In the third term $X$ is known, so $B$ may be replaced by $-B-X=Y-V'$. We may also replace $-V'$ by $V'$, since the triples in $V'$ are independent of everything else and can be negated together with their tags. Now remove the $s$ ordinary summands from $V$ and from $V'$. They are independent of all other variables, so this can only increase the information. What remains are two sums of $t+1$ tagged copies of $Y$ with exactly one summand in common, and Lemma~\ref{shared} applies with $n=t+1$. Divide by $d$ and pass to the limit.
\end{proof}

\begin{prop}\label{sharp}
$\delta\ge\kappa\log(4/3)$.
\end{prop}
\begin{proof}
By Lemma~\ref{basic} the increments of $F$ in $s$ are nonincreasing. Together with Proposition~\ref{extremal}(ii) this gives
\[
 2\bigl(F(2s+1,2t)-F(2s,2t)\bigr)\ge F(2s+2,2t)-F(2s,2t)=F(s+1,t)-F(s,t).
\]
We insert this in Lemma~\ref{difference}. Since $\log(1+1/t)\le1/t$, we obtain for $s\ge0$, $t\ge1$
\begin{equation}\label{step}
 F(s,t+1)\le\tfrac14F(s,t)+\tfrac34F(s+1,t)+\frac\kappa{2t(t+1)} .
\end{equation}
Let $r,k\ge1$, and let $B_k$ be a binomial random variable with parameters $k$ and $\frac34$. Applying \eqref{step} $k$ times and using $F(s,t)\le\kappa\log(s+t)$ from Lemma~\ref{basic} and Jensen's inequality, we find
\[
 F(0,r+k)\le\Ex F(B_k,r)+\sum_{t\ge r}\frac\kappa{2t(t+1)}
 \le\kappa\,\Ex\log(r+B_k)+\frac\kappa{2r}
 \le\kappa\log\bigl(r+\tfrac34k\bigr)+\frac\kappa{2r}.
\]
The left side is $\kappa\log(r+k)-\delta$. Letting $k\to\infty$ gives $\delta\ge\kappa\log\frac43-\frac\kappa{2r}$. Now let $r\to\infty$.
\end{proof}

\begin{rem}
A Gaussian pair $X,Y$ with equal variances and correlation $-\frac12$, as used by Shin, corresponds to $F(s,t)=\frac12\log(s+\frac34t)$ and $\delta=\frac12\log\frac43$, because revealing $X$ leaves $\frac34$ of the variance of $Y$. This function satisfies (i) and (ii) with $\kappa=\frac12$, and \eqref{step} without its last term is an equality for it up to $O((s+t)^{-2})$. So nothing is lost to first order.
\end{rem}

\section{Integer coefficients}\label{coeff}

\begin{prop}\label{digits}
Let $P$ be a symmetric triple, let $a,b,H$ be integers with $|a|,|b|\le H$, $H\ge1$, and let $B\ge2$ be an integer. With $q=3B$,
\[
 h(bX+aY)-M\le\Bigl(1+\frac{\log H}{\log B}\Bigr)\Bigl(\gamma(q^2)+q\bigl(\gamma(q+1)-\gamma(q)\bigr)\Bigr).
\]
\end{prop}
\begin{proof}
Put $l=1+\lfloor\log H/\log B\rfloor$, so that $H<B^l$. Expand $b$ and $a$ in base $B$, with all digits of the same sign as the number, and collect the digits of each place. This gives
\[
 T:=bX+aY=\sum_{j=0}^{l-1}B^jE_j,\qquad E_j=b_jX+a_jY,\quad |a_j|,|b_j|\le B-1 .
\]
Let $W_1,\dots,W_{l-1}$ be independent copies of $X$, independent of $P$, let $W_0=W_l=0$, and put
\[
 V_j=E_j+W_j-BW_{j+1}\qquad(0\le j<l).
\]
Then $\sum_jB^jV_j=T$. Given $P$, the $V_j$ determine all $W_j$, starting with $W_{l-1}$ from $V_{l-1}$ and going down. So \eqref{recovery} with $R=P$ gives
\begin{equation}\label{chain}
 h(T)+(l-1)M\le\sum_{j=0}^{l-1}h(V_j).
\end{equation}

We bound $h(V_j)$. Counted with multiplicity, $V_j$ is a sum of at most $2(B-1)+1+B<q$ terms, each of which is one of $X,Y,W_j,W_{j+1}$ up to sign. The same variable may occur many times. Write $V_j=\xi_1+\dots+\xi_q$, where the missing terms are $0$. Let $K_1,\dots,K_q$ be independent of each other and of everything else, each a sum of $q$ independent copies of $X$. Then
\[
 h(V_j)\le h\Bigl(V_j+\sum_iK_i\Bigr)=h\Bigl(\sum_iK_i\Bigr)+I\Bigl((\xi_i)_i;\sum_i(\xi_i+K_i)\Bigr).
\]
The first term is $M+\gamma(q^2)$. In the second, the variables $\xi_i+K_i$ are independent given $(\xi_i)_i$ and the labels. So it is at most
\[
 I\bigl((\xi_i)_i;(\xi_i+K_i)_i\bigr)\le\sum_iI\bigl((\xi_i)_i;\xi_i+K_i\bigr)=\sum_i\bigl(h(\xi_i+K_i)-h(K_i)\bigr)\le q\bigl(\gamma(q+1)-\gamma(q)\bigr),
\]
because each nonzero $\xi_i$ may be replaced by an independent copy of $X$. Inserting $h(V_j)\le M+\gamma(q^2)+q(\gamma(q+1)-\gamma(q))$ in \eqref{chain} proves the proposition, as $l\le1+\log H/\log B$.
\end{proof}

\begin{prop}\label{impossible}
There is no admissible sequence with $\gamma(2)/d$ bounded and $\limsup D/d<c$.
\end{prop}
\begin{proof}
Otherwise take the sequence in Proposition~\ref{extremal}. Divide the inequality of Proposition~\ref{digits} by $d\log H$ and let the sequence run with $B$ fixed. By \eqref{admissible} and Proposition~\ref{extremal}(i),
\[
 1\le\frac{\kappa}{\log B}\Bigl(2\log(3B)+3B\log\Bigl(1+\frac1{3B}\Bigr)\Bigr)\le\kappa\,\frac{2\log(3B)+1}{\log B}.
\]
For $B\to\infty$ this gives $\kappa\ge\frac12$. By Proposition~\ref{sharp}, $\delta\ge\frac12\log\frac43=c$, which contradicts $\delta<c$.
\end{proof}

\section{From finite sets to symmetric triples}\label{localize}

It remains to produce an admissible sequence from sets that violate \eqref{new}. The first lemma is a form of the Balog--Szemer\'edi--Gowers theorem with a direct proof. For finite subsets of an abelian group we also use Ruzsa's triangle inequality and a case of Pl\"unnecke's inequality (see \cite[\S2.3 and \S6.5]{TV}),
\begin{equation}\label{ruzsa}
 |S-S|\,|A|\le|S+A|^2,\qquad |A+A|\,|A|\le|A-A|^2 .
\end{equation}

\begin{lem}\label{bsg}
Let $0<p\le1$ and $n>0$ be real, let $A,B$ be subsets of an abelian group with at most $n$ elements, and let $G\subset A\times B$ have at least $pn^2$ elements. Suppose that $x+y$ takes at most $n$ values on $G$. Then there is $A_0\subset A$ with
\[
 |A_0|\ge pn/4,\qquad |A_0-A_0|\le2^{16}p^{-7}n .
\]
\end{lem}
\begin{proof}
Regard $G$ as a bipartite graph and let $\Gamma(y)\subset A$ be the set of neighbours of $y\in B$. Call a pair $(x,x')\in A^2$ \emph{bad} if $x,x'$ have fewer than $p^3n/128$ common neighbours, and let $\beta(y)$ be the number of bad pairs in $\Gamma(y)^2$. Then $\sum_y\beta(y)\le p^3n^3/128$, and hence
\[
 \sum_{y\in B}\bigl(pn|\Gamma(y)|-16\beta(y)\bigr)\ge p^2n^3-\tfrac18p^3n^3\ge\tfrac12p^2n^3 .
\]
So there is $y$ with $pn|\Gamma(y)|-16\beta(y)\ge\frac12p^2n^2$. For $\Gamma=\Gamma(y)$ this means that $|\Gamma|\ge pn/2$, and at most $pn|\Gamma|/16$ pairs in $\Gamma^2$ are bad. Let $A_0$ be the set of all $x\in\Gamma$ for which at most $pn/8$ of the pairs $(x,u)$, $u\in\Gamma$, are bad. At most half of $\Gamma$ is removed, so $|A_0|\ge pn/4$.

Let $\Sigma$ be the set of values of $x+y$ on $G$, and let $\Delta$ be the set of all differences that have at least $p^3n/128$ representations $\sigma-\sigma'$ with $\sigma,\sigma'\in\Sigma$. Then $|\Delta|\le128p^{-3}n$. If $(x,u)$ is not bad, then $x-u=(x+z)-(u+z)\in\Delta$, one representation for each common neighbour $z$. For $x,x'\in A_0$ there are at least $|\Gamma|-pn/4\ge pn/4$ elements $u\in\Gamma$ such that neither $(x,u)$ nor $(x',u)$ is bad. Each gives a representation $x-x'=(x-u)-(x'-u)$ by two elements of $\Delta$. Hence $|A_0-A_0|\cdot pn/4\le(128p^{-3}n)^2$.
\end{proof}

A \emph{mark} is a triple $(x,y,z)$ with $x+y+z=0$ in a rational vector space. For a set $E$ of marks and a set $U$, let $E(U)$ be the set of marks in $E$ all of whose three entries lie in $U$.

\begin{prop}\label{local}
For every $\eps\in(0,1)$ there is $C$ with the following property. Let $d\ge C$, let $N$ be a positive integer, and let $E$ be a nonempty finite set of marks such that each of $x,y,z$ takes at most $N$ values on $E$ and $\log(N^2/|E|)\le d$. Then there are a finite set $S$ and a nonempty set $F\subset E(S)$ with
\begin{enumerate}
\item $2\log|S|-\log|F|\le\log(N^2/|E|)+\eps d$,
\item $\log|F|\ge2\log N-Cd$ and $|S|\le3N$,
\item $\log|S+S|\le\log N+Cd$ and $\log|S-S|\le\log N+Cd$.
\end{enumerate}
\end{prop}
\begin{proof}
Let $\mathcal U$ be the set of all entries of marks in $E$, and put $n=3N$ and $p=e^{-d}/18$. Then $|\mathcal U|\le n$ and $|E|\ge e^{-d}N^2=2pn^2$.

\smallskip\noindent\emph{Step 1.} Choose $U\subset\mathcal U$ for which $2n|E(U)|-|E||U|$ is as large as possible. Comparison with $\mathcal U$ gives $2n|E(U)|\ge2n|E|-|E||\mathcal U|\ge n|E|$, that is, $|E(U)|\ge|E|/2\ge pn^2$. Comparison with $U\setminus A$ shows that for every $A\subset U$
\begin{equation}\label{active}
 \text{at least }\frac{|E||A|}{2n}\text{ marks in }E(U)\text{ have an entry in }A .
\end{equation}
A mark is determined by $(x,y)$, and $x+y=-z$ takes at most $n$ values on $E(U)$. So by Lemma~\ref{bsg} there is $A_0\subset U$ with $|A_0|\ge pn/4$ and $|A_0-A_0|\le2^{16}p^{-7}n$.

\smallskip\noindent\emph{Step 2.} For nonempty $A\subset U$ put $m=p|A|/12$ and
\[
 A^*=A\cup\{u\in U:\ -(u+x)\in U\text{ for at least }m\text{ elements }x\in A\}.
\]
We claim that
\begin{equation}\label{grow}
 |E(A^*)|\ge\frac{|E||A|}{4n},\qquad |A^*+A|\le\frac{12}{p|A|}\bigl(n+|A+A|\bigr)|A-A| .
\end{equation}
For the first inequality, consider a mark in $E(U)\setminus E(A^*)$ with an entry $x\in A$. It has another entry $u\in U\setminus A^*$, and the third entry is $-(u+x)\in U$. There are at most $nm$ such pairs $(u,x)$, and each comes from at most $6$ marks. By \eqref{active}, $|E(A^*)|\ge|E||A|/(2n)-6nm$, and $6nm=pn|A|/2\le|E||A|/(4n)$.

For the second inequality, let $K=(-U)\cup(A+A)$. For each $u\in A^*$ there are at least $m$ elements $x\in A$ with $u+x\in K$: if $u\in A$, all $|A|\ge m$ elements will do. So for $x'\in A$ the element $u+x'=(u+x)+(x'-x)$ has at least $m$ representations as a sum of an element of $K$ and an element of $A-A$. This gives $|A^*+A|\,m\le|K||A-A|$.

\smallskip\noindent\emph{Step 3.} Let $A_{i+1}=A_i^*$ for $i\ge0$. We may assume that $d\ge\log72$, and then $|A_i|\ge|A_0|\ge pn/4\ge e^{-2d}n$. By induction there are constants $C_i$, depending only on $i$, with
\[
 \log|A_i-A_i|\le\log n+C_id .
\]
For $i=0$ this is the bound in Step 1. If it holds for $i$, then \eqref{ruzsa} bounds $\log|A_i+A_i|$ by $\log n+(2C_i+2)d$, \eqref{grow} bounds $\log|A_{i+1}+A_i|$ by $\log n+O_i(d)$, and \eqref{ruzsa} bounds $\log|A_{i+1}-A_{i+1}|$ in the same way.

Since $\log n-2d\le\log|A_i|\le\log n$ for all $i$, there is $i\le8/\eps$ with $\log|A_{i+1}|\le\log|A_i|+\eps d/4$. For this $i$ put $S=A_{i+1}$ and $F=E(S)$. By \eqref{grow},
\[
 \log|F|\ge\log|E|+\log|A_i|-\log(4n)\ge\log|E|+\log|S|-\tfrac14\eps d-\log(4n).
\]
In particular $F$ is nonempty. As $|S|\le n=3N$, it follows that
\[
 2\log|S|-\log|F|\le2\log n+\log4-\log|E|+\tfrac14\eps d=\log(N^2/|E|)+\log36+\tfrac14\eps d ,
\]
which gives (i) if $C$ is large in terms of $\eps$. The first inequality for $\log|F|$ also gives $\log|F|\ge2\log N-3d-\log4$, hence (ii). The bound for $|S-S|$ in (iii) has been proved, with a constant depending on $\eps$, and the one for $|S+S|$ follows from \eqref{ruzsa}.
\end{proof}

\section{Proof of Theorem~\ref{main}}\label{finish}

\paragraph{The upper bound for the exponent.}
Suppose that \eqref{new} is false. Then there are $\eta\in(0,c)$, a sequence of pairs $a,b$ with $H\to\infty$, and for each of them a finite set $E_0\subset\Q^2$ with
\begin{equation}\label{fail}
 \log\frac{N(E_0)^2}{F(E_0)}<(c-\eta)\frac{\log N(E_0)}{\log H}.
\end{equation}
In particular $N(E_0)\ge2$. The set $E_0^k\subset(\Q^k)^2$ is a finite set of pairs of vectors, for which the numbers of values of $x$, $y$, $x+y$ and $bx+ay$ are the $k$th powers of those for $E_0$. So we can replace $E_0$ by a power and assume that $d:=\log N/\log H\to\infty$ along the sequence, where $N$ is now the $k$th power of $N(E_0)$. For each value of $bx+ay$ choose one pair $(x,y)$ in $E_0^k$ with this value, and let $E$ be the set of the marks $(x,y,-x-y)$. Then $bx+ay$ is injective on $E$, each entry takes at most $N$ values, and $\log(N^2/|E|)<(c-\eta)d\le d$.

Apply Proposition~\ref{local} with $\eps=\eta/2$ to all terms with $d\ge C$. Let $(x_1,x_2,x_3)$ be a uniformly random mark in $F$. Choose independently a uniformly random permutation $\pi$ of $\{1,2,3\}$ and a uniformly random sign $\tau$, and let
\[
 P=(X,Y,Z)=\tau\,(x_{\pi(1)},x_{\pi(2)},x_{\pi(3)}),\qquad\text{with label }S_P=(\pi,\tau).
\]
This is a symmetric triple. We have $h(P)=\log|F|$ and $M\le\log|S|$, so by (i)
\[
 D=2M-h(P)\le2\log|S|-\log|F|\le(c-\tfrac\eta2)d .
\]
Next, $X+X'$ always lies in $S+S$, $S-S$ or $-(S+S)$ once the signs are known, and $2M\ge h(P)$. So (ii) and (iii) give
\[
 \gamma(2)=h(X+X')-M\le\log N+Cd-\tfrac12\log|F|\le\tfrac32Cd .
\]
For the output let $P'=(x_1',x_2',x_3')$ be a second, independent, uniformly random mark in $F$. For given $(\pi,\tau)$ the three observations
\[
 bX+aY,\qquad \tau X-x_1',\qquad \tau Y-x_2'
\]
determine $bx_1'+ax_2'$, hence $P'$ by injectivity, and then $X$ and $Y$. The last two lie in $S-S$. Therefore
\[
 2\log|F|=h(P,P')\le h(bX+aY)+2\log|S-S| ,
\]
and (ii) and (iii) give $h(bX+aY)\ge2\log N-4Cd$. As $M\le\log(3N)$ and $\log N=d\log H$,
\[
 h(bX+aY)-M\ge d\log H-4Cd-\log3 .
\]
So these trials form an admissible sequence with $\gamma(2)/d$ bounded and $\limsup D/d\le c-\eta/2$. This contradicts Proposition~\ref{impossible}, and \eqref{new} is proved. It says that $(2-\sigma(a,b))\log H\ge c-\eps$ for $H\ge H_0(\eps)$.

\paragraph{The lower bound for the exponent.}
This half follows from \eqref{shin}. For completeness we give a direct construction. Fix an integer $m\ge3$. Let $\Lambda$ be the set of points of $\Z^m$ of Euclidean norm at most $H/3$, and let $E$ be the set of all $(x,y)$ with $x$, $y$ and $x+y$ in $\Lambda$. The map $(x,y)\mapsto bx+ay$ is injective on $E$. Indeed, if $b(x-x')=-a(y-y')$, then $x-x'=av$ and $y-y'=-bv$ with $v\in\Z^m$, since $a,b$ are coprime, and $(x+y)-(x'+y')=(a-b)v$. One of these three vectors has norm $H\|v\|$, and all have norm at most $2H/3$. Thus $v=0$. A linear map $\Z^m\to\Z$ of the form $u\mapsto\sum_iu_iQ^{i-1}$ with $Q$ large is injective on the finite sets of all inputs and outputs, so $E$ gives a set in $\Z^2$ with the same numbers of values. Hence
\[
 2-\sigma(a,b)\le\frac{\log(|\Lambda|^2/|E|)}{\log|\Lambda|}.
\]
As $H\to\infty$ with $m$ fixed, $\log|\Lambda|=m\log H+O_m(1)$ and $|E|/|\Lambda|^2\to\lambda_m$, the probability that $\|u+v\|\le1$ for independent uniformly distributed points $u,v$ of the unit ball in $\R^m$. So the limit superior of $(2-\sigma(a,b))\log H$ is at most $-\frac1m\log\lambda_m$. If the angle between $u$ and $v$ has cosine at most $-\frac12$, then $\|u+v\|^2\le\|u\|^2+\|v\|^2-\|u\|\|v\|\le1$. This cosine has a density proportional to $(1-w^2)^{(m-3)/2}$ on $[-1,1]$, and the integral of this function is at most $2$. Integrating over $[-\frac12-\frac1m,-\frac12]$ gives
\[
 \lambda_m\ge\frac1{2m}\Bigl(1-\bigl(\tfrac12+\tfrac1m\bigr)^2\Bigr)^{(m-3)/2}.
\]
Therefore $\limsup_{m\to\infty}-\frac1m\log\lambda_m\le-\frac12\log\frac34=c$. This completes the proof of Theorem~\ref{main}.\qed

\section{An error term, and what Lean checks}\label{lean}

The release that accompanies this paper contains a Lean~4 proof \cite{Repo}. It covers Theorem~\ref{main}, its consequence for $a/b\to\alpha$ and $b\to\infty$, and Shin's bound \eqref{shin}. For the upper bound for the exponent it follows Sections~\ref{gains}--\ref{finish}. The other direction uses truncated discrete Gaussian laws in place of lattice balls. In the formal statement $\sigma(a,b)$ is the exponent $\SD$ of Li's files, with an empty list of further slopes. It is proved there to be the least exponent for all finite nonempty sets $E\subset\Q^2$. The remarks on entropies and on projective invariance in Section~\ref{intro} are not needed for the proof.

The Lean files also prove a statement that is stronger than Theorem~\ref{main}.

\begin{thm}[proved in Lean only]\label{rate}
There is an absolute constant $C$ such that for all coprime integers $a,b$ with $b>0$ and $a\notin\{0,b\}$
\begin{gather*}
 0\le c-(2-\sigma(a,b))\log H\le C(\log H)^{-1/64},\\
 0\le\sigma(a,b)-\Bigl(2-\frac{\log(4/3)}{\log(a^2-ab+b^2)+\log(4/3)}\Bigr)\le C(\log H)^{-65/64}.
\end{gather*}
\end{thm}

We do not give a proof of Theorem~\ref{rate} here, and nothing else in this paper depends on it. In outline, the compactness argument of Proposition~\ref{extremal} is replaced by a trial that nearly minimises a function of finitely many of the numbers $e(s,t)$, and the errors are followed through Sections~\ref{constant}--\ref{localize}. The left-hand inequalities are Shin's. The exponent $1/64$ was chosen for convenience.

The formal proof builds on the Lean files of Li \cite{LiLean}, from which the definition of the exponent and its basic properties are taken, and on those of Astra \cite{Astra} for finite entropies. Both are distributed under the Apache License 2.0. The final theorems depend only on the three standard axioms of Lean, \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. The release also contains a short program that tests finite inequalities on small examples. They are taken from Lemma~\ref{splitting} and Lemma~\ref{target} for $n=2$, the proof of Lemma~\ref{difference}, Proposition~\ref{digits}, Lemma~\ref{bsg}, \eqref{grow} and Section~\ref{finish}.

\section*{Contributions and use of AI}

The mathematics was found and written by AI systems run by Mack Grenfell. GPT-6.3 Astra, working in Codex, found the proof and wrote the first draft and the Lean files, apart from those of Li and Astra. (This model is not the author of \cite{Astra}, who is an AI persona with its own maintainer.) Claude Opus 5.6 checked the argument line by line and rewrote the paper. In doing so it replaced several steps of the draft by shorter ones from the Lean proof. It also wrote the test program. No person has checked the proofs, and the paper has not been peer reviewed.

\begingroup\small\raggedright
\endgroup

\begin{thebibliography}{99}
\bibitem{Astra} Astra, \emph{How the sum-difference gap depends on the number of slopes}, version 0.2.1, 2026.
\href{https://doi.org/10.5281/zenodo.25683472}{doi:10.5281/zenodo.25683472}.
\bibitem{Bourgain} J. Bourgain, \emph{On the dimension of Kakeya sets and related maximal inequalities}, Geom. Funct. Anal. 9 (1999), 256--282.
\bibitem{CCE} E.~A. Carlen and D. Cordero-Erausquin, \emph{Subadditivity of the entropy and its relation to Brascamp--Lieb type inequalities}, Geom. Funct. Anal. 19 (2009), 373--405. \arxiv{0710.0870}.
\bibitem{GGMT} W.~T. Gowers, B. Green, F. Manners and T. Tao, \emph{Marton's conjecture in abelian groups with bounded torsion}, \arxiv{2404.02244}, 2024.
\bibitem{Repo} M. Grenfell, \emph{The leading constant for three rational projections: Lean proof and tests}, version 1.0.0, 2026. \url{https://github.com/macklpgr/three-rational-projections}.
\bibitem{KT} N.~H. Katz and T. Tao, \emph{Bounds on arithmetic projections, and applications to the Kakeya conjecture}, Math. Res. Lett. 6 (1999), 625--630. \arxiv{math/9906097}.
\bibitem{Li} E. Li, \emph{A proof of Tao's conjecture on sum--difference exponents and rational complexity}, \arxiv{2612.38451v1}, 2026.
\bibitem{LiLean} E. Li, \emph{A Lean 4 formalisation of ``A proof of Tao's conjecture on sum--difference exponents and rational complexity''}, 2026. \url{https://github.com/ericlisg/sum-difference-exponents-lean}.
\bibitem{Shin} T. Shin, \emph{A Gaussian lower bound construction for the sum-difference constant}, \arxiv{2612.36044v1}, 2026.
\bibitem{Tao} T. Tao, \emph{Sum-difference exponents for boundedly many slopes, and rational complexity}, \arxiv{2511.15135v1}, 2025.
\bibitem{TV} T. Tao and V. Vu, \emph{Additive combinatorics}, Cambridge University Press, 2006.
\bibitem{Vaseghi} S. Vaseghi, \emph{The sharp rate for sum-difference exponents with boundedly many rational slopes}, version 1.1, 2026. \href{https://doi.org/10.5281/zenodo.25327186}{doi:10.5281/zenodo.25327186}.
\bibitem{MO} vengy, \emph{Does equation (5.1) in Terence Tao's sum-difference exponents paper have the correct entropy coefficient?}, \href{https://mathoverflow.net/q/516805}{MathOverflow 516805}, 2026.
\bibitem{Zong} Y. Zong, \emph{Sum-difference entropy and the classical value of repeated GHZ}, \arxiv{2612.32114v1}, 2026.
\end{thebibliography}
\end{document}